\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Foundations of Projection Compatibility},
 pdfsubject={Local tests and the decomposition of finite group obstructions},
 pdfkeywords={subdirect product, projection, chief factor, primitive group, nilpotency}}
\newcommand{\runningtitle}{Foundations of Projection Compatibility}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\mathcal D}
\newcommand{\K}{\mathcal K}
\newcommand{\E}{\mathcal E}
\newcommand{\im}{\operatorname{im}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\UT}{\operatorname{UT}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sd}{\leq_{\mathrm{sd}}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\begin{document}
\title{Foundations of Projection Compatibility\\[4pt]
\large Local tests and the decomposition of finite group obstructions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A tuple may pass every test on \(k\) coordinates because different
tests use different witnesses. We study which conditions are still
missing. For \(H\le G_1\times\cdots\times G_n\) with finite \(G_i\),
take a maximal chain from \(H\) to the group of tuples passing all pair tests.
Each step gives a primitive affine permutation group. Its translations
form a simple module for the same group \(H\) at every step. The
multiset of these modules is independent of the chain and determines
all the primitive actions up to permutation isomorphism and reordering.
We recover the same modules, sorted by test size, by joining blocks
along any binary tree. At a split of \(n\) coordinates, the differences
between separately realizable blocks that survive all tests of size
at most \(k\ge2\) form a nilpotent group of class at most
\(\lfloor(n-2)/(k-1)\rfloor\). The bound is sharp for every split.
We characterize equality in the row-count bound for finite relations
and in the orbit bound for transitive relations of prime-power size.
We also determine when pair tests suffice for every subdirect power
of a fixed finite group.
\end{abstract}



\section{Introduction}\label{sec:intro}
Suppose an object has several observable attributes. Which values can occur
together on a single object? The image \(R\) of the observation map contains
exactly those tuples. A test on coordinates \(J\) asks whether the specified
values on \(J\) belong to the projection \(\pi_J R\). For a positive integer
\(k\) put
\begin{equation}\label{eq:closure}
 R^{[k]}=\bigcap_{1\le |J|\le k}\pi_J^{-1}(\pi_JR).
\end{equation}
We call \(R^{[k]}\) the \emph{\(k\)-closure} and write \(\kappa(R)\)
for the least \(k\) with \(R^{[k]}=R\). This is the test size, or
arity, needed to determine \(R\). For example, in the binary relation
\[
 R=\{000,110,101,011\},
\]
the three pairs of \(111\) are witnessed by three different rows.
Here \(R^{[2]}=\{0,1\}^3\) and \(\kappa(R)=3\). Regarding the rows as
vectors, a single parity equation accounts for the gap.

For a subgroup \(H\) of a finite direct product, \eqref{eq:closure} gives
a descending chain of groups. The index \([H^{[k]}:H]\) measures the
size of the gap. What information does the index omit? In
Example~\ref{ex:sign}, two tests each reduce the number of candidates
by the same prime factor. One removes a direction fixed by \(H\),
the other a direction on which \(H\) acts by a sign. We ask whether
such distinctions persist when we change how the tests are organized.

\subsection{Main results}
All groups in the statements below are finite. After replacing each coordinate
group by the image of \(H\), we may assume that \(H\sd\prod_{i=1}^n G_i\),
where \(\sd\) denotes a subgroup surjecting onto each factor. No normality
of \(H\) in its closure is required. A maximal step \(Y<X\) means that
there is no subgroup strictly between \(Y\) and \(X\). Its faithful action
is the image of \(X\) on the left cosets of \(Y\). An affine action on
a vector space \(V\) consists of maps \(v\mapsto Av+b\). In the primitive
actions below all translations occur and the linear part acts irreducibly.

\begin{mainA}[Chain independence]
Fix \(H\le R\le P\le H^{[2]}\). In any maximal chain from \(R\) to \(P\),
the faithful action of every step is affine and primitive. Its regular translation
group \(V\), with the conjugation action of \(H\), is a simple
\(\F_pH\)-module for some prime \(p\). The multiset of these modules,
including their characteristics, depends only on \(H,R,P\). It determines
the length, the multiset of indices and the multiset of permutation
isomorphism types of the steps.
\end{mainA}

Write \(\D_H(P,R)\) for this multiset. Addition combines multiplicities.
For example, \(\D_H(H^{[j-1]},H^{[j]})\) records the conditions first
detected at size \(j\ge3\). The index of a step remembers only the order
of its translation group. Theorem A retains the action on that group.

A second way to impose conditions is to join blocks. Given two blocks
that each have a witness, the question is whether they have a common
witness. For the parity example the split \(12\mid3\) compares
\(x_1+x_2\) with \(x_3\) in \(\F_2\). In a general group the two values
lie in a common quotient and their difference is a product \(xy^{-1}\).

\begin{mainB}[Discrepancies at a split]
Divide the coordinates into nonempty blocks \(L,R\). The two projected
groups have a common quotient \(Q\) in which agreement is equivalent to
joint realization. The differences that survive all tests on at most
\(k\) coordinates form a normal subgroup \(C_k\) of \(Q\). For \(k,l\ge1\),
\[
 [C_k,C_l]\le C_{k+l-1},\qquad
 \cl(C_k)\le\floor{\frac{n-2}{k-1}}\quad(k\ge2).
\]
For each prime \(p\), prescribed split and \(2\le k<n\), there is an
example in finite \(p\)-groups attaining the class bound.
\end{mainB}

Here \(\cl\) denotes nilpotency class, with \(\cl(1)=0\).
The filtration in Theorem B concerns two blocks considered in isolation.
When a split occurs inside a larger system, some discrepancies may already
have been excluded by tests elsewhere.

\begin{mainC}[Comparison with successive gluing]
Fix a rooted binary tree on the coordinate set and any order with children
before parents. Start at \(H^{[k]}\), \(k\ge2\), and at each internal node
require agreement in its common quotient. Let \(E_v(k)\) be the group of
differences still attained immediately before node \(v\) is tested.
The final group is \(H\), and
\begin{equation}\label{eq:headline}
 [H^{[k]}:H]=\prod_v |E_v(k)|,\qquad
 \D_H(H^{[k]},H)=\sum_v a_{H,v}(E_v(k)).
\end{equation}
Here \(a_{H,v}(E_v(k))\) records the simple factors under the conjugation
action induced by \(H\). For a fixed tree and order, the factors lost in
passing from \(k\) to \(k+1\) are obtained from the sections
\(E_v(k)/E_v(k+1)\).
\end{mainC}

Sections~\ref{sec:local} and~\ref{sec:size} treat arbitrary relations,
then transitive relations, including the prime-order Latin hypercube
case. Section~\ref{sec:group} gives a dichotomy for subdirect powers
and describes a single increase in test size. The group-theoretic
proofs of A, B and C occupy Sections~\ref{sec:chain}--\ref{sec:tree}.
Section~\ref{sec:examples} shows what a change of tree can alter.

\subsection{Context and scope}
Projection closure is the join of the projected relations in the theory
of constraint networks. The identity \(R=R^{[k]}\) is the
\(k\)-representability condition of \cite{Gottlob}, also called
\(k\)-decomposability. Our starting bounds use
the coset intersection method of Domokos \cite{Domokos,DS}. At prime-power
equality in Theorem~\ref{th:latin}, a projection of the relation
is the graph of a Latin hypercube. This connects the problem to
isotopic transitivity \cite{KP}. The test concerns existence of a common
witness. Uniqueness of an object with given observations is a separate
question about the fibers of the observation map.

The analysis of critical relations by Kearnes and Szendrei
\cite{KSgroup,KSalg} explains the role of abelian sections in reduced
subdirect products. We use their exchange argument at a deletion
projection. The interval \([H,H^{[2]}]\) permits arbitrary intermediate
subgroups. Within that interval we retain the action of the same bottom
group on every factor. Kuperberg, Lyons and Zieve
\cite{KLZ} obtain chain length and index invariance for transitive
actions admitting an element with at most two orbits or a transitive
quasi-Hamiltonian subgroup. In permutation group terminology
Theorem A gives a Jordan--H\"older theorem for imprimitivity systems in the sense of
Muzychuk and Pakovich \cite{MP}. Their Theorem~2.9 treats intervals in
which every intermediate subgroup is the product of the stabilizer with
its core. Example~\ref{ex:dihedral} shows why that hypothesis need not
hold here.

Forney and Trott \cite[Theorems~5.2 and~5.6]{FT} describe the common
state space of a group code across a partition, the state difference
and its coset interpretation. Their Corollary~7.7 decomposes successive
observable quotients for abelian group codes using consecutive time
intervals. Here the tests range over all coordinate subsets of bounded
size. For linear codes, Kashyap \cite[eqs.~(1)--(2)]{Kashyap} describes
Forney's construction of minimal state spaces on a tree. There an edge cuts the entire set
of coordinates. Here we split the projection at a node and keep only
differences extending to a tuple that satisfies all tests imposed so far.
Theorem C compares these remaining groups through the actions on their
factors.

Connections between small projections and nilpotent quotients occur in
work of Bridson, Howie, Miller and Short \cite{BHMS}, Kuckuck
\cite{Kuckuck}, and Mayr and Ru\v{s}kuc \cite{MR}.
In particular, the numerical class bound in Theorem B occurs in
Kuckuck's single-factor argument. We specify its relation to our groups
in Section~\ref{sec:split}. The issues addressed here are the whole
filtration at an arbitrary split, sharpness with the split fixed, and its
comparison with the intrinsic module factors in Theorem A.

\section{Local tests and missing equations}\label{sec:local}
Let \(I=\{1,\ldots,n\}\), \(n\ge1\), and let
\(\varnothing\ne R\subseteq\prod_{i\in I}X_i\). We take \(X_i=\pi_iR\)
unless stated otherwise. Write \(R_J=\pi_J R\) and give the empty
projection one value. For a family \(\E\) of nonempty subsets covering
\(I\), put \(R^{[\E]}=\bigcap_{J\in\E}\pi_J^{-1}(R_J)\).
This is the largest relation having the prescribed projections on
\(\E\). Indeed, it contains \(R\), and its projections lie in the
specified sets. In particular, closure at a fixed level is idempotent,
and
\[
 \prod_i X_i=R^{[1]}\supseteq R^{[2]}\supseteq\cdots
 \supseteq R^{[n]}=R,\qquad
 \kappa(R)=\min\{k\ge1:R^{[k]}=R\}.
\]
We set \(R^{[k]}=R\) for \(k\ge n\). In particular, a relation with
\(\kappa(R)=1\) is the full product of its coordinate images.

\begin{proposition}[Linear and character duality]\label{prop:dual}
Suppose \(R\le\bigoplus_i X_i\) is a linear subspace with finite-dimensional
coordinate spaces over a field. Put \(W=R^\perp\) and let \(W_{\le k}\)
be the span of the forms in \(W\) with at most \(k\) nonzero coordinate
blocks. Then
\begin{equation}\label{eq:dual}
 R^{[k]}=(W_{\le k})^\perp,\qquad
 R^{[k]}/R\simeq (W/W_{\le k})^*.
\end{equation}
For a subgroup of a finite abelian product, let \(W\) be the group of
characters into \(\Q/\Z\) vanishing on \(R\). Let \(W_{\le k}\) be the
subgroup generated by those members of \(W\) that are nonzero on at
most \(k\) coordinate blocks. Then
\(\widehat{R^{[k]}/R}\simeq W/W_{\le k}\).
\end{proposition}
\begin{proof}
A form on the \(J\)-coordinates vanishes on \(R_J\) exactly when its
extension by zero belongs to \(W\). Intersecting inverse images amounts
to summing these annihilators. Double annihilation gives the first
identity, and the pairing between \(R^{[k]}/R\) and \(W/W_{\le k}\) is
perfect. Finite character duality gives the same argument for abelian
groups.
\end{proof}

Thus the least sufficient test size is the least support bound on a
generating family of equations. For the zero-sum relation on \(n\ge2\)
copies of a field the only equation up to scale uses every coordinate.
Its arity is \(n\) although its codimension is one. More generally, let a
linear code of dimension \(r<n\) over \(\F_q\) project bijectively onto
every \(r\)-set of coordinates. Every test of size at most \(r\) is
vacuous. Fix one such set. Each remaining coordinate is a linear
combination of the fixed coordinates, so tests of size \(r+1\)
suffice. Thus every such maximum distance separable code has
\(\kappa=r+1\) for \(1\le r<n\).

\begin{remark}[Unrestricted intersection patterns]
The tests on \(y\) ask whether the sets
\(F_i=\{x\in R:x_i=y_i\}\) have common elements. Their intersection
pattern alone has no dimension-free restriction, even for affine
conditions. To see this, fix a finite simplicial complex with all
singleton faces. Take a vector
space with one basis vector for every facet. Associate to vertex \(i\)
the affine hull of the vectors indexed by facets containing \(i\).
For any nonempty subfamily the intersection consists of the vectors of coefficient sum one supported
on the common facets. It is nonempty exactly for a face. Thus even affine
subspaces can have arbitrary finite intersection patterns. Taking
the quotient map by the direction of each subspace realizes these
subspaces as fibers of coordinate maps.
\end{remark}

\section{Size bounds and extremal relations}\label{sec:size}
For \(y\in\prod_i X_i\), call \(J\) \emph{minimally incompatible} if
\(y_J\notin R_J\) while \(y_T\in R_T\) for all \(T\subsetneq J\).
If every such \(J\) has size at most \(k\ge1\), then \(\kappa(R)\le k\). A local
witness of large size alone gives no matching lower bound, since a
different test involving outside coordinates may exclude every extension
of the witness.

\begin{proposition}[The finite bound]\label{prop:finite}
If \(|R|=N\), then \(\kappa(R)\le\min(n,N)\). For \(N\ge2\), equality
\(\kappa(R)=N\) holds precisely for the relation of the \(N\) unit
vectors in \(\{0,1\}^N\), allowing independent relabeling of values,
permutation of coordinates, repetition of columns and addition of
constant columns.
\end{proposition}
\begin{proof}
Fix a missing tuple \(y\). For a minimally incompatible \(J\), choose
for each \(i\in J\) a row
matching \(y\) on \(J\setminus\{i\}\). Two different omitted coordinates
require different rows, so \(|J|\le N\). Every missing tuple has such a
restriction.

If \(\kappa(R)=N\), take \(y\in R^{[N-1]}\setminus R\). Its minimal
witness \(J\) has size \(N\) and the chosen rows exhaust \(R\). Label
the matching values by \(0\) and the unique exceptions by \(1\). On
\(J\) the rows are the unit vectors \(e_i\). For a column \(j\notin J\)
let \(C\subseteq J\) index the rows matching \(y_j\). If
\(|C|\le N-2\), the test on \(C\cup\{j\}\) excludes every row, a
contradiction. Hence the column is constant or has a single exceptional
entry. Conversely, choose zero on each unit column and its copies,
and the required values on constant columns. Any \(N-1\) columns miss
at least one exceptional row index, so that row passes the test.
No row gives the entire tuple. This argument includes \(N=2\),
where the two original columns are retained even though they are
equivalent under a relabeling.
\end{proof}

A finite relation is \emph{transitive} if a subgroup
\(G\le\prod_i\Sym(X_i)\) acts transitively on its rows. The action
permutes values within coordinates and fixes the coordinate labels.
Let \(\Omega(N)\) count prime factors with multiplicity, with
\(\Omega(1)=0\).

\begin{theorem}[A bound for one orbit]\label{th:orbit}
For a transitive relation with \(N\) rows,
\[
 \kappa(R)\le\min\{n,1+\Omega(N)\}\le 1+\floor{\log_2N}.
\]
If \(J\) is minimally incompatible, the sizes of the projections along
any flag from \(\varnothing\) to a set of size \(|J|-1\) in \(J\),
adding one coordinate at each step, strictly increase by integral factors
and divide \(N\).
\end{theorem}
\begin{proof}
We use the coset argument of \cite[Lemma~5]{Domokos} with the stabilizer
of the chosen row as the lower endpoint. Fix \(x\in R\) and let
\(K_i=\operatorname{Stab}_G(x_i)\), \(K_T=\bigcap_{i\in T} K_i\).
Each prescribed coordinate determines a coset \(g_iK_i\) of elements
sending \(x_i\) to that value. On a proper subset \(T\) of \(J\) the
intersection is a nonempty coset of \(K_T\). Each added condition
strictly shrinks the intersection, since a redundant condition would
remain redundant after intersecting with all the remaining cosets. Now
\(|R_T|=[G:K_T]\) and \(N=[G:K_I]\). The flag has at most
\(\Omega(N)\) strict steps. The case \(N=1\) follows directly.
\end{proof}

\begin{theorem}[Prime-power equality]\label{th:latin}
Suppose \(R\) is transitive, \(|R|=p^s\) for a prime \(p\) and \(s\ge2\),
and \(\kappa(R)=s+1\). Then some \(s+1\) coordinates identify \(R\)
bijectively, after relabeling, with
\begin{equation}\label{eq:V}
 V=\{x\in\F_p^{s+1}:\textstyle\sum_i x_i=0\}.
\end{equation}
Every faithful transitive coordinatewise group on these rows has the
form \(V\rtimes U\) with \(U\le\F_p^\times\) acting by common scalars.
All other coordinates can be relabeled as constants or nonzero linear
functionals on \(V\). Conversely, adjoining such columns to \eqref{eq:V}
preserves transitivity, and the resulting relation has arity \(s+1\)
exactly when \(W_{\le s}\ne W\) in Proposition~\ref{prop:dual}.
\end{theorem}
\begin{proof}
Choose \(y\in R^{[s]}\setminus R\) and a minimal witness \(J\).
Since all \(s\)-tests pass, Theorem~\ref{th:orbit} gives \(|J|=s+1\).
All \(s\) steps of each flag consequently have index \(p\). Varying the
order gives \(|R_T|=p^{|T|}\) for every \(T\subsetneq J\). In particular
each projection obtained by deleting one coordinate of \(J\) is full
and identifies the rows bijectively.

The faithful group embeds into \(\Sym(p)^{s+1}\) by restriction to \(J\),
since that projection already distinguishes the rows.
A Sylow \(p\)-subgroup \(D\) has order at least \(p^s\) by transitivity.
Its image on each coordinate embeds in a cyclic subgroup of order \(p\).
Label these alphabets so that \(D\) acts by translations. Every nonidentity
translation moves every tuple, so \(|D|\le|R|=p^s\). The rows on \(J\)
are therefore one coset of a codimension-one translation space. Full
deletion projections force all coefficients of its defining form to be
nonzero. Choose a row as origin and rescale to obtain \eqref{eq:V}.

A coordinatewise permutation preserving \(V\) can be composed with a
translation in \(V\) to fix zero. The resulting permutations \(f_i\)
satisfy \(f_i(t)=-f_j(-t)\) for \(i\ne j\), by considering rows with
two nonzero entries. As there are at least three coordinates, all \(f_i\)
are the same odd function. Rows with entries \(u,v,-u-v\) imply additivity.
Over \(\F_p\) the function is scalar multiplication. The acting group
contains every translation, proving the assertion about \(U\).

The chosen labels also work for any other faithful transitive group
on these rows. It embeds in \(V\rtimes\F_p^\times\), whose unique
Sylow \(p\)-subgroup is \(V\), and transitivity forces it to contain \(V\).

An additional coordinate is an equivariant image of the regular
translation action of \(V\). Its values can thus be labeled by \(V/D_i\)
for a subspace \(D_i\), with the coordinate map the quotient. If the
quotient has dimension \(d\ge2\), complete its \(d\) independent linear
components to a dual basis with \(s-d\) of the original coordinates.
These at most \(s-1\) blocks identify one row for any candidate in
\(R^{[s]}\). Testing them together with each remaining coordinate forces
the entire candidate to be that row, a contradiction. Thus \(d\le1\).
The converse follows from translation invariance,
Theorem~\ref{th:orbit} and \eqref{eq:dual}, dropping constant columns.
\end{proof}

\begin{corollary}[Latin hypercubes of prime order]\label{cor:latin}
An isotopically transitive Latin \(s\)-cube of prime order \(p\), \(s\ge2\),
is isotopic to iterated addition in \(\F_p\).
\end{corollary}
\begin{proof}
The Latin property means that in \(y=f(x_1,\ldots,x_s)\) any one
of the \(s+1\) variables is uniquely determined by the others.
Thus the graph has \(p^s\) rows and every deletion projection is
bijective onto the full product. Every proper test is vacuous, so the
arity is \(s+1\). Isotopic transitivity means transitivity under
coordinatewise permutations preserving the graph. Apply
Theorem~\ref{th:latin} and negate the output coordinate. The resulting
independent relabelings of the inputs and output give the isotopy.
\end{proof}

Krotov and Potapov proved the order-five case and suggested the
prime-order conclusion in \cite[Theorem~6 and \S8]{KP}.
For squares, reduction by isotopy to a loop, \cite[Theorem~1]{KP}
and Wilson's theorem that every \(G\)-loop of prime order is cyclic
\cite{Wilson} give the same conclusion. Extra coordinates are
material to the equality hypothesis in Theorem~\ref{th:latin}. For
example, a single additional coordinate recording the entire row reduces
the arity of \eqref{eq:V} to two.

\section{Finite group relations}\label{sec:group}
We now assume \(H\sd\prod_{i\in I}G_i\) with the \(G_i\) finite. For any
subgroup each projection is a subgroup, so its closures are subgroups.
We write \([A,B]\) for the subgroup generated by commutators
\(aba^{-1}b^{-1}\), and \(\gamma_1(A)=A,\ \gamma_{j+1}(A)=[\gamma_j(A),A]\).

\paragraph{The permutation interpretation.}
Let \(H\) act on the disjoint union \(\Omega=\bigsqcup_iG_i\) by left
translations on each summand. For \(k\ge2\), the action of \(H^{[k]}\)
is exactly the permutation \(k\)-closure of \(H\), the group preserving
each \(H\)-orbit on \(\Omega^k\) setwise. Indeed, preserving the orbits
of pairs \((1_i,g)\) in a summand forces any such permutation to
act there as \(g\mapsto t_i g\), where \(t_i\) is the image of \(1_i\).
Shorter tuples may be padded by repetitions. Testing tuples of
identities from distinct summands then gives \(t\in H^{[k]}\).
Conversely, a witness on the summands met by a tuple agrees with
\(t\) on that tuple. See \cite{CP} for the abelian pair-closure problem
and \cite{PSV} for restrictions on composition factors in general
permutation closures. Our use of regular actions on the summands is
essential to this identification.

\subsection{When do pair tests always suffice?}
\begin{theorem}[Fixed-group dichotomy]\label{th:dichotomy}
For \(G\) finite let \(b(G)=\sup\{\kappa(H):n\ge1,\ H\sd G^n\}\).
Then \(b(1)=1\). For \(G\ne1\),
\[
 b(G)=
 \begin{cases}
 2&\text{if every composition factor of \(G\) is nonabelian},\\
 \infty&\text{if \(G\) has an abelian composition factor}.
 \end{cases}
\]
\end{theorem}
\begin{proof}
In the first case every composition factor of \(H\) is nonabelian.
Indeed, project away the last coordinate and induct on \(n\).
The projection kernel identifies with a normal subgroup of the last
factor, by subdirectness. In particular every normal subgroup of \(H\)
is perfect, since a nontrivial abelianization would contribute an
abelian composition factor. For normal subgroups \(A,B,C\) of \(H\),
\[
 [A,B]=A\cap B,\qquad
 A\cap(BC)=[A,BC]=[A,B][A,C]=(A\cap B)(A\cap C).
\]
The first equality uses the perfectness of \(A\cap B\). Thus the normal
subgroup lattice is distributive. Write \(K_i=\ker(\pi_i|_H)\). The
possible lifts of a prescribed coordinate form a coset of \(K_i\). If
these cosets intersect pairwise they have a common point. In fact, by
induction let \(h\) belong to the first \(j-1\) cosets and write the
next one as \(xK_j\). Then
\[
 h^{-1}x\in\bigcap_{i<j}K_iK_j
 =\Big(\bigcap_{i<j}K_i\Big)K_j.
\]
This gives the next common lift. Hence \(H^{[2]}=H\). A two-coordinate
diagonal attains equality.

In the other case, a chief series gives a quotient \(E\) of \(G\)
containing a nonzero elementary abelian normal subgroup \(A\) of
characteristic \(p\). Write \(D=E/A\) and choose a normalized section.
In the resulting coordinates multiplication has the form
\[
 (a,u)(b,v)=(a+u\cdot b+f(u,v),uv).
\]
Conjugation on \(A\) factors through \(D\) since \(A\) is abelian.
For any positive multiple \(m\) of \(p\) consider the relation
\[
 S=\{((a_1,u),\ldots,(a_m,u)):\textstyle\sum_i a_i=0\}\le E^m .
\]
The sum of the error terms in a product is \(mf(u,v)=0\), so \(S\)
is a finite multiplicatively closed set containing the identity and
hence a group. Every proper projection coincides with that of the
larger group requiring only equality of the \(D\)-coordinates, since
one free entry corrects the sum. That larger group strictly contains
\(S\), as witnessed by a single nonzero entry of \(A\) over the
identity of \(D\). This gives subdirectness and \(\kappa(S)=m\). Under the coordinatewise
surjection \(G^m\to E^m\), taking full inverse images commutes with
projection closure, since omitted coordinates lift independently.
The inverse images therefore give unbounded arity.
\end{proof}

The first implication is consistent with the critical-relation criterion
of \cite[Theorem~2.5]{KSalg} and the higher-commutator inclusion of
\cite[Theorem~4.1]{MR}. The section calculation on the other side
allows nonsplit extensions. The subdirect hypothesis is essential to
the formulation. Restricting arbitrarily to a cyclic subgroup of a
factor would permit the zero-sum examples irrespective of \(G\).

\subsection{Deletion of one coordinate}
We give the exchange argument explicitly. It uses the auxiliary axes
of Kearnes and Szendrei \cite[Lemma~2.5]{KSgroup} in a form that
applies to an arbitrary deletion closure.

\begin{lemma}[The deletion step]\label{lem:delete}
Let \(m\ge3\), \(S\sd\prod_{i=1}^m G_i\), and \(P=S^{[m-1]}\).
Identify \(G_i\) with its axis in the product and put
\[
 A_i=P\cap G_i,\quad B_i=S\cap G_i,\quad
 A=\prod_i A_i,\quad D=S\cap A .
\]
Then \(D\trianglelefteq P\), and
\[
 P/D=(A/D)\rtimes(S/D),\qquad
 A/D\simeq A_i/B_i \quad(1\le i\le m).
\]
The group \(A/D\) is abelian.
\end{lemma}
\begin{proof}
One-coordinate deletion gives \(P=SA_i\) for each \(i\).
In fact a tuple of \(P\) agrees off coordinate \(i\) with an element
of \(S\), and the difference lies on the \(i\)-th axis.
Both \(A_i,B_i\) are normal in \(G_i\), by surjectivity.
For \(a,b\in A_i\), choose distinct \(j,\ell\ne i\) and
\(u\in A_j,\ v\in A_\ell\) with \(au,bv\in S\).
The axes commute across coordinates, so
\([a,b]=[au,bv]\in B_i\). Thus \([A,A]\le\prod_i B_i\le D\).
The group \(D\) is normalized by \(A\) and by \(S\), hence by \(P\).
The product \(P=AS\) now gives the semidirect decomposition.
Intersecting \(P=SA_i\) with \(A\) gives \(A=DA_i\), and
\(D\cap A_i=B_i\).
\end{proof}

\begin{proposition}[Successive affine tests]\label{prop:affine}
For \(3\le j\le n\), put \(P=H^{[j-1]}\) and \(R=H^{[j]}\).
There is an abelian group \(M_j\) with a \(P\)-action and a map
\(z_j:P\to M_j\) satisfying
\[
 z_j(xy)=z_j(x)+x\cdot z_j(y),\qquad R=z_j^{-1}(0).
\]
The map \(xR\mapsto z_j(x)\) identifies the left cosets with the
orbit of zero under the affine action \(x*w=z_j(x)+x\cdot w\).
\end{proposition}
\begin{proof}
For each \(j\)-set \(J\) apply Lemma~\ref{lem:delete} to \(S=H_J\)
and its deletion closure on \(J\). In the semidirect product use
the projection to the complement for the linear action and the
translation component for the crossed homomorphism. Its kernel in the
deletion closure is \(S\). The projection of \(P\) lies in this closure
since every proper subtuple on \(J\) passes. This inclusion suffices.
A tuple that passes within \(J\) may fail to extend outside it. Pull the actions and maps
back along these projections and take the direct sum over \(J\).
The stabilizer of zero is \(R\), giving the coset statement.
\end{proof}

The image of a crossed homomorphism is in general an orbit. Nothing
in this argument requires the sets of cosets to be quotient groups.

\section{A chain theorem for the pair closure}\label{sec:chain}
A chief factor \(A/B\) of \(P\) is a nontrivial minimal normal subgroup
of \(P/B\). A subgroup \(R\le P\) \emph{covers} it if \(A\le RB\),
and \emph{avoids} it if \(R\cap A=R\cap B\). A subgroup that covers or avoids every chief factor
is called a CAP-subgroup. Ballester and Ezquerro
\cite[Theorem~3.3]{BE} showed that for such a subgroup, the covered
factors in any two chief series can be matched by order. Petrillo
\cite{Petrillo} studies the property in direct products. Requiring it
in every intermediate overgroup gives the strong cover-avoidance
property \cite{BES}. We need two further facts in our interval.
The matching must keep track of an action by the fixed group \(H\),
and it must describe the primitive actions on arbitrary maximal
subgroup chains.

\subsection{The action on a chief factor}
\begin{lemma}[One coordinate carries the action]\label{lem:coordinate}
Let \(H\le P\le\prod_iG_i\) have the same single-coordinate images.
For each chief factor \(A/B\) of \(P\), some \(K_i=\ker(\pi_i|_P)\)
centralizes \(A/B\). In particular \(H\) and \(P\) induce the same
automorphism group of \(A/B\). Every \(H\le R\le P\) covers or avoids
this factor. Intersecting a chief series of \(P\) with \(R\) and
deleting repetitions gives a chief series of \(R\) with the covered
factors, equivariantly for \(H\).
\end{lemma}
\begin{proof}
Each \([A,K_i]B/B\) is normal in \(P/B\) and contained in \(A/B\).
If all were nontrivial, each would equal \(A/B\). Successively
commuting in \(P/B\) would give
\[
 [A,K_1,\ldots,K_n]B=A,
\]
using left-nested commutators. The group inside the brackets lies in
every \(K_i\) by normality, and their intersection is trivial. Thus some
\(K_i\) centralizes the factor. Since \(P=HK_i\), the two conjugation
images coincide.

The subgroup \((R\cap A)B/B\) is invariant under \(H\), hence under
\(P\), so is either trivial or all of \(A/B\). In the latter case the
natural isomorphism
\((R\cap A)/(R\cap B)\simeq A/B\) respects conjugation by \(R\).
Any \(R\)-invariant subgroup of the right side is \(P\)-invariant,
so the factor is chief for \(R\). Applying this to each term proves
the assertion about the series.
\end{proof}

To see why abelian chief factors are elementary abelian, take a prime
\(p\) dividing the order of the factor. The subgroup of elements
annihilated by \(p\) is nontrivial and characteristic, so it is the
entire factor. By Lemma~\ref{lem:coordinate}, each such factor
remains simple as an \(H\)-module over its prime field. When pair
projections agree, \(H\) and \(P\) even induce the same simultaneous
action on any two chief factors of \(P\). Indeed the intersection of
the two selected kernels centralizes both and supplements \(H\).

\begin{theorem}[Conservation of nonabelian factors]\label{th:cover}
If \(H\le P\le H^{[2]}\), then \(H\) covers every nonabelian chief
factor of \(P\). In particular \(H\) and \(P\) have the same nonabelian
simple composition factors with multiplicities.
\end{theorem}
\begin{proof}
For \(n\le2\) there is equality. Let \(n\ge3\) and take \(i\) given by
Lemma~\ref{lem:coordinate} for the nonabelian chief factor \(A/B\).
For each \(j\ne i\), pair agreement gives \(P=H(K_i\cap K_j)\).
Choose arbitrary \(a_j\in A\), and write
\[
 a_j=h_j e_j,\qquad h_j\in H,\quad e_j\in K_i\cap K_j .
\]
Modulo \(B\), every error \(e_j\) centralizes every \(a_\ell\).
Therefore the left-nested commutator of the \(h_j=a_j e_j^{-1}\), in
any fixed order of the \(n-1\) indices, equals the product of those
of the \(a_j\) and of the \(e_j^{-1}\) modulo \(B\). Indeed the subgroups generated by the two lists commute
elementwise modulo \(B\), so this factorization follows by induction
on the number of entries. The error commutator belongs to \(\bigcap_i K_i=1\). Thus every such commutator
of the \(a_j\) belongs to \(HB\). A nonabelian minimal normal subgroup
is perfect because its derived group is nontrivial and characteristic.
Consequently these commutators generate \(A/B\) modulo \(B\), giving
\(A\le HB\). Apply Lemma~\ref{lem:coordinate} and refine the chief
series to composition series.
\end{proof}

\subsection{The invariant and maximal steps}
Let \(\K_H\) be the free abelian group on the isomorphism classes
\([V]\) of simple finite \(\F_pH\)-modules over all primes \(p\), retaining
the prime as part of the label. We identify a sum with nonnegative
coefficients with its multiset. If \(H\le X\le H^{[2]}\), define
\[
 a_H(X)=\sum_{\substack{A/B\text{ in a chief series of }X\\ A/B\text{ abelian}}}
 [A/B],\qquad
 \D_H(P,R)=a_H(P)-a_H(R)\quad(H\le R\le P\le H^{[2]}).
\]
The brackets use the action of \(H\) by conjugation. The chief
Jordan--H\"older theorem with operators gives independence of the
chosen series \cite{KSbook}. Explicitly, two distinct minimal normal
subgroups \(M,N\) of \(X\) have trivial intersection and commute.
The two series through \(M,MN\) and \(N,MN\) have the same factors
with their \(X\)-actions, since \(MN/M\simeq N\) and \(MN/N\simeq M\).
Induction in the quotients compares any two chief series, preserving
the conjugation actions on restriction to \(H\).

\begin{theorem}[Relative Jordan--H\"older formula]\label{th:chain}
For \(H\le R\le P\le H^{[2]}\), the following statements hold.
\begin{enumerate}
\item \(\D_H(P,R)\) is the multiset of the factors avoided by \(R\)
in any chief series of \(P\). All these factors are abelian and simple
over \(H\). For \(R\le T\le P\),
\[
 \D_H(P,R)=\D_H(P,T)+\D_H(T,R),\qquad
 [P:R]=\prod_{[V]} |V|^{m_V},
\]
where \(m_V\) is the multiplicity in \(\D_H(P,R)\).
\item For a maximal chain
\(R=P_0<P_1<\dots<P_t=P\) there are simple \(H\)-modules \(V_i\)
such that
\(\D_H(P,R)=\sum_{i=1}^t [V_i]\) and
\begin{equation}\label{eq:step}
 P_i/\core_{P_i}(P_{i-1})\ \curvearrowright\ P_i/P_{i-1}
 \ \simeq_{\rm perm}\ V_i\rtimes\im(H\to\GL(V_i))\ \curvearrowright\ V_i .
\end{equation}
Here the core is the largest normal subgroup contained in the stabilizer.
In particular \(t=\sum m_V\), and every index is a prime power.
\end{enumerate}
\end{theorem}
\begin{proof}
Intersect a chief series of \(P\) with \(R\). Lemma~\ref{lem:coordinate}
gives exactly the covered factors, and Theorem~\ref{th:cover} shows
that all avoided factors are abelian. Cancellation gives the first
assertion. The order identity follows by dividing the products of
the chief-factor orders. Additivity follows by subtraction.

Consider a maximal step \(Y<X\) in this interval. In a chief series of
\(X\), take the first term \(A\) from the bottom not contained in \(Y\),
with predecessor \(B\). Thus \(B\le Y\), and \(Y\) avoids \(A/B\).
Maximality gives \(X=AY\). In particular all factors above \(A\) are
covered and
\[
 X/B=(A/B)\rtimes(Y/B),\qquad Y\cap A=B.
\]
The single avoided factor \(V=A/B\) is abelian and simple under \(H\).
Identify \(X/Y\) with \(V\) via \(aY\leftrightarrow aB\).
Then \(V\) acts by translation and \(Y\) acts by conjugation.
The linear image of \(Y\) is exactly the image of \(H\), by
Lemma~\ref{lem:coordinate}. Factoring out the kernel gives the claimed
faithful action, primitive by maximality. Its translation group is
intrinsic, since a normal subgroup disjoint from it centralizes it,
and the centralizer of an abelian regular group in the symmetric group
is that regular group itself. Thus \(V\) is the unique minimal normal
subgroup of the faithful action. This proves \eqref{eq:step}. Additivity gives
the multiset formula. Isomorphic \(H\)-modules intertwine both the
translations and the linear images, proving Theorem A.
\end{proof}

\begin{corollary}[The arity filtration]\label{cor:arity}
Put \(d_j(H)=\D_H(H^{[j-1]},H^{[j]})\) for \(3\le j\le n\). Then
\[
 \D_H(H^{[k]},H)=\sum_{j=k+1}^n d_j(H)\quad(k\ge2).
\]
The multiset on the left is empty precisely when \(H^{[k]}=H\).
\end{corollary}
\begin{proof}
Apply additivity along the chain of closures and use the index formula
in Theorem~\ref{th:chain}. Each nonempty summand contributes a factor
of at least two to the index.
\end{proof}

\subsection{Which coordinates can contribute a given module?}
For a simple \(\F_pH\)-module \(V\) let \(b_i(V)\) count the abelian
chief factors of \(G_i\) isomorphic to \(V\) when the conjugation action
is pulled back along \(H\to G_i\). Count factors in one chief series.
The operator argument above makes the count intrinsic. Let \(m_V(d)\)
denote the multiplicity of \(V\) in a multiset \(d\).

\begin{corollary}[A cumulative coordinate bound]\label{cor:coordinates}
For \(2\le k\le n\) and any simple \(\F_pH\)-module \(V\),
\begin{equation}\label{eq:boundV}
 \sum_{j=k+1}^n m_V(d_j(H))\le
 \min_{\substack{J\subseteq I\\ |J|=k}}\ \sum_{i\notin J} b_i(V).
\end{equation}
Thus a module occurring at level \(j\) must occur in at least \(j\)
coordinates with the same pulled-back action. If \(c_p(G_i)\) counts
the factors isomorphic to the cyclic group of order \(p\) in a
composition series of \(G_i\), then
\[
 v_p([H^{[k]}:H])\le
 \min_{\substack{J\subseteq I\\ |J|=k}}\ \sum_{i\notin J}c_p(G_i).
\]
\end{corollary}
\begin{proof}
Put \(X=H^{[k]}\). Fix \(J\) of size \(k\), so \(X_J=H_J\).
Starting with \(J\), adjoin the remaining coordinates in any order.
For \(Y=H,X\), write \(Y_T=\pi_TY\). When \(i\) is appended to
the current set \(T\), let
\[
 N_Y=\ker(Y_{T\cup\{i\}}\longrightarrow Y_T)\le G_i.
\]
Here we identify the kernel with its image on the \(i\)-th axis.
It is normal in \(G_i\) by subdirectness, and \(N_H\le N_X\).

Count the abelian chief factors of each projection with their actions
pulled back to \(H\). These are simple by Lemma~\ref{lem:coordinate}
applied to \(H_T\le Y_T\) and by the surjection \(H\to H_T\).
A chief series of \(Y_{T\cup\{i\}}\) through \(N_Y\) gives the old
factors of \(Y_T\) above the kernel. Below it the action is exactly
conjugation through \(G_i\), since the projection onto \(G_i\) is
surjective. Thus the series below \(N_Y\) can be taken from a
chief series of \(G_i\) passing through both \(N_H\) and \(N_X\).

Subtracting the two counts, the increment for \(V\) is precisely
its multiplicity between \(N_H\) and \(N_X\) in this common series.
This is at most \(b_i(V)\). The initial difference is zero, and the
final difference is \(m_V(\D_H(X,H))\). Summing over the appended
coordinates and minimizing over \(J\) proves \eqref{eq:boundV}.
Taking \(k=j-1\) proves the support assertion. For the valuation
bound, keep \(J\) fixed and sum the inequalities over characteristic
\(p\), weighted by \(\dim_{\F_p} V\). By the index formula this gives
\(v_p([X:H])\) on the left. On the right each abelian \(p\)-chief
factor contributes its dimension to \(c_p(G_i)\), and nonabelian
chief factors have no cyclic composition factors. Now minimize over
\(J\).
\end{proof}

\paragraph{Sharpness for elementary abelian groups.}
For a prime \(p\ge n\), prescribe \(G_i=\F_p^{b_i}\) with arbitrary
integers \(b_i\ge0\). All conjugation actions are trivial. Choose distinct
\(\alpha_i\in\F_p\). For each \(1\le t\le\max_i b_i\), put
\(S_t=\{i:b_i\ge t\}\). On the \(t\)-th entries of these coordinates
take the evaluations of a single polynomial of degree less than \(k\)
at \((\alpha_i)_{i\in S_t}\), choosing the polynomials independently
for different \(t\). Let \(H\) be the resulting subspace. Interpolation
gives all values on any \(k\) coordinates. On each layer, \(k\) values
determine all others when \(|S_t|>k\), and shorter layers are free.
Hence \(H^{[k]}=\prod_iG_i\) and \(H^{[k+1]}=H\), with
\[
 \log_p[H^{[k]}:H]=\sum_t\max\{|S_t|-k,0\}
      =\min_{|J|=k}\sum_{i\notin J} b_i .
\]
Indeed the \(k\) largest heights \(b_i\) remove \(\min\{k,|S_t|\}\)
entries in every layer. Both bounds are therefore attained.

\paragraph{An action-sensitive test.}
Corollary~\ref{cor:coordinates} gives
\(\kappa(H)\le\max\{2,\max_p|\{i:c_p(G_i)>0\}|\}\), since all
higher indices are one. The action condition can eliminate a prime
even when all coordinates have a composition factor of that order. For example, take \(G_1=G_2\)
cyclic of odd prime order \(p\) and \(G_3\) dihedral of order \(2p\).
The \(p\)-chief factors have trivial action on the first two coordinates
and nontrivial action on the third for any subdirect \(H\).
There is no common module, so every such \(H\) is pairwise determined.

\begin{proposition}[Realization of a primitive step]\label{prop:primitive}
Every finite primitive affine group \(V\rtimes L\), with \(L\le\GL(V)\)
irreducible over a prime field and \(V\ne0\), occurs as a maximal step
for any prescribed number \(m\ge3\) of coordinates.
\end{proposition}
\begin{proof}
In \((V\rtimes L)^m\) let \(P\) consist of tuples \(((v_i,\ell))_i\)
having a common linear part. Impose \(\sum_i v_i=0\) to get \(H\).
Every proper projection of \(H\) equals that of \(P\), and \(P\) is
pairwise determined. The surjection \(P\to V\rtimes L\) sending a tuple
to \((\sum_i v_i,\ell)\) takes \(H\) onto the point stabilizer, with
kernel contained in \(H\). Irreducibility makes that stabilizer maximal,
and the semidirect product acts faithfully on the corresponding cosets. Hence
\(H^{[m-1]}=P\), \(\kappa(H)=m\), and the desired action
occurs.
\end{proof}

\section{Discrepancies at a split}\label{sec:split}
Let \(H\sd\prod_{i\in I}G_i\) be finite, \(I=L\sqcup R\), and let both
blocks be nonempty. Write \(H_U=\pi_U H\), \(K_U=\ker(\pi_U|_H)\) and
\(K_\varnothing=H\). Set
\[
 Q=H/(K_LK_R),\qquad q:H\twoheadrightarrow Q,\qquad
 A_U=q(K_U)\ (U\subseteq L),\qquad B_V=q(K_V)\ (V\subseteq R).
\]
Write \(\ell:H_L\to Q\) and \(s:H_R\to Q\) for the maps induced by \(q\). The
subgroups in each family are normal, decrease with inclusion and satisfy the
commutator inclusions
\begin{equation}\label{eq:union}
 [A_U,A_{U'}]\le A_{U\cup U'},\qquad
 [B_V,B_{V'}]\le B_{V\cup V'}.
\end{equation}
Indeed \([K_U,K_{U'}]\le K_{U\cup U'}\). Thus \(A_\varnothing=B_\varnothing=Q\) and \(A_L=B_R=1\). Define
\begin{equation}\label{eq:cuts}
 C_k=\bigcap_{\substack{U\subseteq L,\ V\subseteq R\\ |U|+|V|\leq k}} A_U B_V
 \quad(k\geq 1),\qquad n=|L|+|R|.
\end{equation}
Here \(C_1=Q\) and \(C_k=1\) for \(k\geq n\). We retain the split in the notation \(C_k(L,R)\) when several splits occur.

\begin{theorem}[The obstruction at a split]\label{th:split}
For \(x\in H_L\), \(y\in H_R\), the pair \((x,y)\) belongs to \(H^{[k]}\) if and only if
\[
                 z(x,y)=\ell(x)s(y)^{-1}\in C_k.
\]
It belongs to \(H\) if and only if \(z(x,y)=1\). Every value in \(C_k\) occurs. Moreover
\begin{equation}\label{eq:cutbr}
 [C_k,C_l]\leq C_{k+l-1},\qquad
 \cl(C_k)\leq\left\lfloor\frac{n-2}{k-1}\right\rfloor\quad(k\geq2)
\end{equation}
with class zero for the trivial group.
\end{theorem}

\begin{proof}[Proof of the point criterion]
Choose lifts \(h,h'\) of \(x,y\) in \(H\). A test on \(U\cup V\) passes precisely when
\(hK_U\) meets \(h'K_V\), equivalently \(h(h')^{-1}\in K_UK_V\) by normality. The
latter product contains \(K_LK_R\), so this is exactly the test in \(Q\). For the
whole set it is equality in \(Q\). Surjectivity of \(\ell\) permits every value
with \(y=1\). On \(H_L\times H_R\) the map satisfies
\[
 z(pp')=z(p)\,s(y)z(p')s(y)^{-1},\qquad p=(x,y).
\]
Thus the difference is a crossed homomorphism with possibly nonabelian target.
Equality of two values is equivalent to equality of the corresponding left
cosets of \(H\).
\end{proof}

\begin{lemma}[Two chains in a modular lattice]\label{lem:cutchains}
Let \(d\ge0\). For descending chains \(A_0,\ldots,A_{d+1}\) and
\(B_0,\ldots,B_{d+1}\) starting at the top of a modular lattice,
\[
 \bigwedge_{u=0}^{d+1}(A_u\vee B_{d+1-u})
        =\bigvee_{u=0}^{d}(A_u\wedge B_{d-u}).
\]
\end{lemma}
\begin{proof}
The endpoint terms of the meet are the top element. More explicitly, the meet of the terms indexed by \(1,\ldots,j\) is
\[
 A_j\ \vee\ \bigvee_{u=0}^{j-1}(A_u\wedge B_{d-u})
 \qquad (1\le j\le d+1).
\]
For the induction step all the displayed meet terms on the right are below
\(B_{d-j}\). Intersect with \(A_{j+1}\vee B_{d-j}\) and apply modularity twice,
using \(A_{j+1}\le A_j\). At \(j=d+1\) the final \(A_{d+1}\) is absorbed by
\(A_d\wedge B_0\).
\end{proof}

\begin{proof}[Proof of \eqref{eq:cutbr}]
Fix \(U,V\) with \(|U|+|V|\le k+l-1\). Order each set and denote
prefixes of length \(a\) by \(U_a,V_a\) and suffixes by \(U'_a,V'_a\).
A length exceeding the size of the set denotes the whole set.
Since \(C_k\le A_{U_a}B_{V_{k-a}}\) for \(0\le a\le k\),
Lemma~\ref{lem:cutchains} in the modular lattice of normal subgroups
of \(Q\), applied first to prefixes and then separately to suffixes, gives
\[
 C_k\le\prod_{a+b=k-1}(A_{U_a}\cap B_{V_b}),\qquad
 C_l\le\prod_{c+e=l-1}(A_{U'_c}\cap B_{V'_e}).
\]
For any pair of factors we have \(a+c\ge|U|\) or \(b+e\ge|V|\).
Otherwise \(k+l-2\le |U|+|V|-2\le k+l-3\). In the first case the
prefix and suffix cover \(U\), so the commutator lies in \(A_U\) by
\eqref{eq:union}. In the second it lies in \(B_V\). Commutators of
normal subgroups distribute over products. Intersecting the resulting
bounds \(A_U B_V\) proves the first inclusion. It follows by induction
that \(\gamma_j(C_k)\le C_{1+j(k-1)}\). This group is trivial when
\(j(k-1)\ge n-1\), giving the class bound.
\end{proof}

\begin{corollary}[When do the cosets form a quotient group?]\label{cor:normal}
Let \(S_k=H^{[k]}\cap(H_L\times H_R)\). The map \(z\) identifies
the set of left cosets of \(H\) in \(S_k\) with \(C_k\). Moreover,
\[
 H\trianglelefteq S_k \quad\Longleftrightarrow\quad C_k\le Z(Q).
\]
In that case \(z\) induces a group isomorphism \(S_k/H\simeq C_k\).
\end{corollary}
\begin{proof}
The point criterion gives the bijection. Under \(\ell\times s\)
the group \(S_k\) maps onto \((C_k\times1)\rtimes\diag Q\),
and \(H\) is the full preimage of the diagonal. Conjugation by
\((c,1)\) takes \((u,u)\) to \((cuc^{-1},u)\). Thus the diagonal
is normal in this image precisely when \(C_k\) is central in \(Q\).
Centrality also turns the crossed identity into a homomorphism law.
For \(k=1\) this recovers the abelian state space criterion of
\cite[Theorem~5.6]{FT}.
\end{proof}

\paragraph{Comparison with the single-coordinate estimate.}
If \(L=\{i\}\), identify \(Q\) with \(G_i/(H\cap G_i)\). Then
\(C_k\) is the intersection of the images of \(\pi_i(K_V)\) for
\(|V|\le k-1\) in this quotient. For \(2\le k\le n\) it lies in the
intersection obtained by partitioning the other coordinates into
\(\ceil{(n-1)/(k-1)}\) blocks of size at most \(k-1\). Kuckuck
\cite[Lemma~3.3]{Kuckuck} treats virtual surjectivity onto \(k\)-tuples.
The proof bounds the class of that block intersection modulo the axis,
and
\(\ceil{(n-1)/(k-1)}-1=\floor{(n-2)/(k-1)}\). For \(k=2\) compare
also \cite[Theorem~4.1(a)]{MR}. The two-chain calculation gives the
mixed inclusion for all levels and allows both blocks to be large.

\section{Sharpness for every split}\label{sec:sharp}
We first construct a block whose partial kernels have prescribed images.
The construction uses the ordered products on a Boolean cube familiar
from the study of nilpotent quotients \cite[\S3]{KMR} and filtered
cube groups \cite[\S6]{GT}. We need different subgroups at subsets of
the same size and control of all the kernel images simultaneously.

\begin{lemma}[Realizing one block]\label{lem:block}
Let \(M\) be a finite nonempty set. Suppose \(D_S\trianglelefteq Q\)
for \(S\subseteq M\), where \(D_\varnothing=Q,\ D_M=1\), the family is
decreasing under inclusion, and
\([D_S,D_T]\le D_{S\cup T}\). There is a pairwise determined
subdirect product \(P\) on \(M\) and a surjection \(f:P\to Q\) such that
\[
 f\bigl(\ker(\pi_S|_P)\bigr)=D_S\quad(S\subseteq M).
\]
If \(Q\) is a finite \(p\)-group, so are all the coordinate groups.
\end{lemma}
\begin{proof}
For \(g\in D_S\) let \(u_S(g)\) be the function on \(2^M\) equal to
\(g\) on supersets of \(S\) and to \(1\) elsewhere. Order the subsets
by any linear extension of inclusion. With pointwise multiplication
consider the ordered products
\[
 w=\prod_{S\subseteq M}u_S(g_S),\qquad g_S\in D_S.
\]
They form a subgroup of \(Q^{2^M}\). Indeed,
\([u_S(g),u_T(h)]=u_{S\cup T}([g,h])\).
Each tail of the ordered product is therefore a subgroup normalized by
the preceding factor, by descending induction. Evaluation at \(T\) gives
the ordered product of the \(g_S\) for \(S\subseteq T\). Its last term
is \(g_T\), so all coefficients are uniquely recovered.

Use as coordinate \(i\) the restriction of \(w\) to \(2^{M\setminus\{i\}}\),
with coordinate group the full image of this restriction. All proper
coefficients occur, and \(g_M=1\), so the combined map is injective.
Denote its image by \(P\). A tuple passing the pair tests prescribes
the same coefficient on every overlap, by uniqueness there. The resulting
single set of proper coefficients, together with \(g_M=1\), produces
the tuple, proving \(P=P^{[2]}\).

Define \(f(w)=w(M)\). Constant functions give surjectivity. Vanishing
on the coordinates in \(S\) is equivalent to \(g_T=1\) whenever
\(T\) fails to contain \(S\). Hence \(w(M)\in D_S\), and \(u_S(g)\)
realizes any \(g\in D_S\). The construction only takes subgroups and
images of finite powers of \(Q\). For a singleton it gives the identity
map of \(Q\).
\end{proof}

\begin{proposition}[Realization at a prescribed split]\label{prop:real}
Any two decreasing normal families \(A_U,B_V\) on \(L,R\), with
the stated endpoints and \eqref{eq:union}, occur in \eqref{eq:cuts}
with both block images pairwise determined.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:block} to obtain \(f_L:P_L\to Q\) and \(f_R:P_R\to Q\).
Take the fiber product of these two maps. It projects onto both groups,
and its map to \(Q\) has kernel \(\ker f_L\times\ker f_R=K_LK_R\).
For any element of a partial kernel on the left, lift its image on the
right to obtain an element of the corresponding kernel in the fiber
product. This gives exactly \(A_U\), and the argument for \(B_V\)
is identical.
\end{proof}

\begin{theorem}[Attainment]\label{th:attain}
For each prime \(p\), split \(L,R\), and \(2\le k<n\), there is a
subdirect product of finite \(p\)-groups for which \(C_k=Q\) has class
\(c=\floor{(n-2)/(k-1)}\).
\end{theorem}
\begin{proof}
Choose \(c\) pairs of nonnegative integers \((a_i,b_i)\) with
\[
 a_i+b_i=k-1,\qquad \sum_i a_i\le |L|-1,\qquad \sum_i b_i\le |R|-1.
\]
This is possible by allocating \(c(k-1)\le n-2\) units between the
two capacities and grouping the units into packets of size \(k-1\).
For \(Q=\UT_{c+1}(\F_p)\), the upper unitriangular group, assign weights
to the elementary subgroups \(X_{ij}=\{1+t e_{ij}:t\in\F_p\}\), \(i<j\),
by
\[
 a(i,j)=\sum_{h=i}^{j-1}a_h,\qquad b(i,j)=\sum_{h=i}^{j-1}b_h .
\]
Generate \(A_U\) by the \(X_{ij}\) with \(a(i,j)\ge |U|\), and \(B_V\)
by those with \(b(i,j)\ge |V|\). A nontrivial elementary commutator
concatenates adjacent intervals and adds their weights. Thus conjugation
by elementary matrices preserves each family member, and commutators of
generators satisfy \eqref{eq:union} since \(|U\cup U'|\le |U|+|U'|\).
Normality extends these inclusions to the generated groups. The capacity
bounds give \(A_L=B_R=1\).

If \(|U|+|V|\le k\), each \(X_{i,i+1}\) belongs to \(A_U\) or \(B_V\).
Failure of both would give \(a_i+b_i\le k-2\). These adjacent subgroups
generate \(Q\), so \(C_k=Q\). The superdiagonal filtration bounds the
class by \(c\), and the commutator along \(1,2,\ldots,c+1\) gives the
nonidentity element \(1+e_{1,c+1}\) in \(\gamma_c(Q)\).
Proposition~\ref{prop:real} realizes the data over finite \(p\)-groups.
This completes Theorem B.
\end{proof}

\begin{corollary}[One singleton block]\label{cor:flags}
For \(|R|=1\) the possible filtrations on a prescribed finite \(Q\)
are exactly the normal chains
\[
 Q=C_1\ge C_2\ge\cdots\ge C_n=1,\qquad
 [C_i,C_j]\le C_{\min(n,i+j-1)}.
\]
Consequently the minimum number of coordinates for a nontrivial finite
nilpotent group of class \(c\) to occur as \(C_k=Q\), \(k\ge2\), is
\(c(k-1)+2\).
\end{corollary}
\begin{proof}
Necessity follows from Theorem~\ref{th:split}. For sufficiency set
\(A_U=C_{|U|+1}\) and use the identity on \(R\) in
Proposition~\ref{prop:real}. Formula~\eqref{eq:cuts} recovers the
given chain. At \(n=c(k-1)+2\) put \(C_1=Q\) and
\(C_i=\gamma_{\ceil{(i-1)/(k-1)}}(Q)\) for \(2\le i\le n\).
The lower central commutator rule and subadditivity of the ceiling
give the required inclusions. Then \(C_k=Q\) and \(C_n=1\).
The reverse bound follows from \eqref{eq:cutbr}.
\end{proof}

When \(C_k=Q\) is nonabelian, the normality criterion in
Corollary~\ref{cor:normal} excludes a quotient group interpretation
of the coset set. For class bounds in the distinct setting of normal
quotients of subdirect products see \cite{Gor,KMR}.

For a concrete transition, take \(Q\) dihedral of order eight.
Corollary~\ref{cor:flags} realizes \(C_1=C_2=Q,\ C_3=Q'=Z(Q),\
C_4=1\) on a split of type \(3+1\). Thus \(H\) has index eight in
\(S_2\) and is nonnormal there, whereas \(H\) is normal of index two
in \(S_3\). The same relation exhibits both behaviors.

\begin{example}[A nonmodular interval]\label{ex:dihedral}
Take \(Q=\langle r,s\mid r^4=s^2=1,\ srs=r^{-1}\rangle\) of order
eight. On five coordinates put \(D_S=Q\) for \(|S|\le2\),
\(D_S=Q'=\langle r^2\rangle\) for \(|S|=3,4\), and \(D_I=1\).
The union rule follows from \(Q'\le Z(Q)\) and the fact that two
sets of size at most two have union of size at most four.
Apply Lemma~\ref{lem:block} and let \(H=\ker f\). For any pair \(S\),
every element of \(P\) can be adjusted into \(H\) by an element
trivial on \(S\), since \(D_S=Q\). Hence \(H^{[2]}=P\).

The interval \([H,P]\) is isomorphic to the subgroup lattice of \(Q\).
For \(A=\langle s\rangle\le C=\langle r^2,s\rangle\) and
\(B=\langle rs\rangle\), one has \(B\cap C=1\) and
\(\langle A,B\rangle=Q\). Thus \(\langle A,B\cap C\rangle=A\)
whereas \(\langle A,B\rangle\cap C=C\).
Also \(A\) has trivial core in \(Q\), so its inverse image in \(P\)
is strictly larger than the product of \(H\) with its core in \(P\).
Nevertheless Theorem A applies. Every maximal chain here has three
steps, each of degree two.
\end{example}

\section{Successive gluing}\label{sec:tree}
We compare the chain invariant with the split test. Fix a rooted binary
tree with leaves labeled by \(I\). List the internal nodes
\(v_1,\ldots,v_{n-1}\) so that children precede parents. At \(v\)
write \(S_v=L_v\sqcup R_v\) for the leaf sets of the node and its
children. Use Theorem~\ref{th:split} on \(H_{S_v}\). Its common quotient
can be computed in \(H\) as
\[
 Q_v=H/(K_{L_v}K_{R_v}),\qquad q_v:H\twoheadrightarrow Q_v ,
\]
since the kernel \(K_{S_v}\) of the projection onto the node lies in
both child kernels. Write \(\ell_v,s_v\) for the quotient maps of the
two child images.

For \(k\ge2\), start with \(P_0(k)=H^{[k]}\). At position \(j\),
with \(v=v_j\), use
\begin{align}
 \phi_v(w)&=(\ell_v(w_{L_v}),s_v(w_{R_v}))=(x,y),&
 z_v(w)&=xy^{-1},\nonumber\\
 P_j(k)&=\{w\in P_{j-1}(k):z_v(w)=1\},&
 E_v(k)&=z_v(P_{j-1}(k)).\label{eq:algorithm}
\end{align}
The labels \(v\) presuppose the chosen ordering. We distinguish
\(E_v(k)\) from \(C_k(L_v,R_v)\), which is computed on the node alone.

\begin{proposition}[The groups at a node]\label{prop:node}
The maps in \eqref{eq:algorithm} are defined on the indicated domains,
and \(P_{n-1}(k)=H\). At node \(v_j\),
\begin{align}
 E_v(k)&\trianglelefteq Q_v,\quad
 E_v(k)\le C_k(L_v,R_v),&
 \cl(E_v(k))&\le\floor{\frac{|S_v|-2}{k-1}},\nonumber\\
 \phi_v(P_{j-1}(k))&=(E_v(k)\times1)\rtimes\diag Q_v,&
 [P_{j-1}(k):P_j(k)]&=|E_v(k)|.\label{eq:node}
\end{align}
\end{proposition}
\begin{proof}
At a leaf the value is already in the true image. At each internal
node the preceding tests place its two child values in the true child
images. Equality in \(Q_v\) then imposes exactly membership in
\(H_{S_v}\). Thus every \(P_j(k)\) is the preimage of a diagonal under
a homomorphism on \(P_{j-1}(k)\), contains \(H\), and the root imposes
membership in \(H\). For a single leaf equality holds from the start.

The image of \(\phi_v\) contains the whole diagonal via \(H\).
Multiplying \((x,y)\) by \((y^{-1},y^{-1})\) on the right identifies
\(E_v(k)\times1\) with the intersection of the image and \(Q_v\times1\).
Diagonal conjugation gives normality in \(Q_v\), and the resulting
semidirect product gives the index. Since the restriction of every
candidate to \(S_v\) passes the local \(k\)-tests, Theorem~\ref{th:split}
gives the remaining assertions.
\end{proof}

\subsection{Recovering the same factors}
Let \(D\) and \(E\) be normal subgroups of \(Q_v\) with \(D\le E\)
and \(E\) nilpotent. Define
\(a_{H,v}(E/D)\) by a maximal chain of \(Q_v\)-normal subgroups between
\(D\) and \(E\). Sum the classes of its factors with the action of \(H\)
through \(q_v\). Write \(a_{H,v}(E)\) if \(D=1\). This is the same
operator convention as in Section~\ref{sec:chain}, here using an
external action. To justify it, let \(A/B\) be a step. As a nontrivial
normal subgroup of the finite nilpotent group \(E/B\), it meets its
center nontrivially. This follows by taking the last nontrivial term
of the sequence obtained by commuting \(A/B\) repeatedly with \(E/B\).
The intersection is \(Q_v\)-invariant, so \(A/B\le Z(E/B)\).
Minimality makes it elementary abelian, simple under \(Q_v\), hence
simple under \(H\). The same two-minimal-subgroups argument used for
Theorem~\ref{th:chain} gives independence and additivity along sections.

\begin{theorem}[Comparison at each level]\label{th:comparison}
For every internal node \(v=v_j\),
\begin{equation}\label{eq:nodefactor}
 \D_H(P_{j-1}(k),P_j(k))=a_{H,v}(E_v(k)).
\end{equation}
In particular \eqref{eq:headline} holds for every tree and ordering.
Keeping the tree and ordering fixed, \(E_v(k+1)\le E_v(k)\), and
for \(2\le k<n\),
\begin{equation}\label{eq:graded}
 d_{k+1}(H)=\sum_v a_{H,v}\bigl(E_v(k)/E_v(k+1)\bigr).
\end{equation}
\end{theorem}
\begin{proof}
Put \(X=P_{j-1}(k)\), \(Y=P_j(k)\), \(N=\ker(\phi_v|_X)\), and
\(E=E_v(k)\). Then \(N\le Y\) and
\[
 (X/N,Y/N)\simeq\bigl((E\times1)\rtimes\diag Q_v,\ \diag Q_v\bigr).
\]
Choose a chief series through \(N\) and the preimage of \(E\times1\).
Inside \(E\times1\) its factors are exactly those given by a maximal
\(Q_v\)-invariant series in \(E\), since conjugation by the first
factor acts by elements of \(Q_v\) as well. The subgroup \(Y\) covers
everything below \(N\) and above the preimage of \(E\times1\).
It avoids precisely the intervening factors. On them \(H\) acts by
diagonal conjugation through \(q_v\). Theorem~\ref{th:chain} proves
\eqref{eq:nodefactor}. Summing this identity and multiplying the
indices in \eqref{eq:node} proves \eqref{eq:headline}.

The groups \(P_j(k+1)\) lie in \(P_j(k)\) by induction, since the
same tests are imposed on a smaller initial group. The images \(E_v\)
are nested accordingly, and both are normal in \(Q_v\). Subtract
the two formulas in \(\K_H\) and use Corollary~\ref{cor:arity} and
additivity for \(Q_v\)-invariant sections to obtain \eqref{eq:graded}.
This proves Theorem C.
\end{proof}

\subsection{Witnesses and equations}
At a successful node, let \(h_L,h_R\in H\) represent the two child
values. Factor \(h_L^{-1}h_R=uv\) with \(u\in K_{L_v}\) and
\(v\in K_{R_v}\). Then \(h_Lu=h_Rv^{-1}\) represents both children.
Repeating this constructs a single witness. The procedure uses the
actual coordinate maps of \(H\) or equivalent subgroup data. Low-order
projections alone can be identical for distinct relations. Testing an
individual tuple also differs from computing every image \(E_v(k)\),
which requires the intermediate subgroups.

For linear relations, \(z_v\) is linear and
\(P_{j-1}(k)/P_j(k)\simeq E_v(k)\). Taking annihilators gives a
filtration of \(W/W_{\le k}\) with factors \(E_v(k)^*\), by
Proposition~\ref{prop:dual}. For finite abelian groups the same
argument uses characters. In the general group case \eqref{eq:crossnode}
below gives successive abelian tests. With \(E=E_v(k)\), restrict to
the subgroup where \(z_v(w)\in\gamma_a(E)\). Modulo
\(\gamma_{a+1}(E)\) one has
\begin{equation}\label{eq:crossnode}
 \overline z_v(ww')=\overline z_v(w)+s_v(w_{R_v})\cdot\overline z_v(w'),
\end{equation}
where the action is conjugation on the abelian section. The zero set
imposes membership in \(\gamma_{a+1}(E)\). This follows from the crossed
identity in the proof of Theorem~\ref{th:split} and the fact that
the lower central subgroups are characteristic.

\section{What changes with the tree?}\label{sec:examples}
\begin{example}[An obstruction removed by an outside coordinate]
Let \(T=\{(a,b,c)\in\F_2^3:a+b+c=0\}\) and take
\[
 H=\{(a,b,c,(a,b,c)):(a,b,c)\in T\}\le\F_2^3\times T.
\]
Every pair involving the last coordinate checks one component of the
stored triple. Thus \(H^{[2]}=H\). In a tree containing the node
\(\{1,2,3\}\) with split \(\{1,2\}\mid\{3\}\), the isolated test compares
\(a+b\) with \(c\) in \(\F_2\). All pairs of the triple occur, so
\(C_2=\F_2\) at this split. Yet \(E_v(2)=0\), since no nonzero
discrepancy extends past the outside tests.
\end{example}

\begin{example}[The same degrees with distinct actions]\label{ex:sign}
Let \(p\) be an odd prime and let \(L=\{1,-1\}\) act on
\(V=\F_p\oplus\F_p\) by \(\epsilon(a,b)=(a,\epsilon b)\). In
\((V\rtimes L)^4\) let \(P\) consist of tuples
\(((a_i,b_i,\epsilon))_{i=1}^4\) with a common sign. Put
\[
 f_+(w)=a_1+a_2+a_3,\qquad f_-(w)=b_2+b_3+b_4,\qquad
 H=\{w\in P:f_+(w)=f_-(w)=0\}.
\]
The map \(w\mapsto(f_+(w),f_-(w),\epsilon)\) is a surjective
homomorphism onto \(V\rtimes L\), and \(H\) is the inverse image of
the sign subgroup. This subgroup is nonnormal because conjugating
the negative sign by a nonzero translation in the second summand
moves it. Thus \(H\) is nonnormal in \(P\).

On any pair the only constraint is agreement of signs. Indeed the
two sums can be corrected independently in omitted components.
On a larger subset exactly the equations whose entire supports are
present must hold, by the same argument. Therefore
\(H^{[2]}=P,\ H^{[3]}=H\), and \([P:H]=p^2\). Denote the trivial
and sign modules of \(H\) inflated from \(L\) by \(V_+\) and \(V_-\).
In the first tree below, the first three leaves together impose \(f_+=0\),
and the root then imposes \(f_-=0\). In the second tree these roles
are reversed. In the third, both tests occur at the root.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Tree & Nonzero factors below the root & Root factors\\
\midrule
\((((1,2),3),4)\) & \([V_+]\) & \([V_-]\)\\
\((1,(2,(3,4)))\) & \([V_-]\) & \([V_+]\)\\
\(((1,2),(3,4))\) & none & \([V_+]+[V_-]\)\\
\bottomrule
\end{tabular}
\end{center}
The entries follow by projecting onto the indicated sums with the
common sign. In each one-equation step the translation group is the
corresponding one-dimensional summand. In the two-equation step the
two summands give a chief series inside the translations. In all cases
\[
 d_3(H)=[V_+]+[V_-].
\]
Both maximal steps have index \(p\). Their faithful permutation groups
have orders \(p\) and \(2p\), respectively.
\end{example}

The number of nontrivial node tests can therefore change even when
the length of every maximal refinement is fixed. The multiset
\(\D_H(H^{[2]},H)\) records the simple modules with their actions.
The family \((d_j(H))_{3\le j\le n}\) also records the test size at
which each contribution disappears. Neither description specifies the
extensions between factors.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\fontsize{9.6pt}{11.4pt}\selectfont

\endgroup
\end{document}